\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.14in,textheight=8.75in,top=1.10in,headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{182D43}
\definecolor{teal}{HTML}{08625C}
\definecolor{muted}{HTML}{485E73}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
  pdftitle={Three copies of the controlled-sign tensor},pdfauthor={David Gehring},
  pdfsubject={Four-legged tensors over the rational numbers}]{hyperref}
\fancypagestyle{opening}{\fancyhead{}}
\newtheorem{theorem}{Theorem}

\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\lead}[1]{{\bfseries\color{teal}#1}\enspace}
\newcommand{\Q}{\mathbb Q}

\newcommand{\vect}{\operatorname{vec}}

\newcommand{\TT}{^{\mathsf T}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\eto}[2]{\href{https://hexagonmath.org/pdf/2612.04265v4\#page=#1}{#2}}
\newcommand{\collier}[2]{\href{https://github.com/mikec-ai/math-research/blob/eb30c9866ca9ec26543083be3c0145526e217503/constructions/atg/#1}{#2}}
\newcommand{\ganz}[2]{\href{https://hexagonmath.org/pdf/2612.11016v1\#page=#1}{#2}}
\newcommand{\opening}[1]{\thispagestyle{opening}
  {\color{teal}\sffamily\small\bfseries A COMPANION PROOF IN LEAN\par}
  \vspace{5pt}{\color{ink}\LARGE\bfseries #1\par}
  \vspace{4pt}{\large David Gehring}\hfill
  {\small\color{muted}\href{https://github.com/skippyssk}{github.com/skippyssk}}\par
  \vspace{4pt}{\color{teal}\hrule height .8pt}\vspace{8pt}}
\newcommand{\credits}{\lead{Methods and authorship.}David Gehring directed the project and maintains the sources. OpenAI Codex and its delegated agents generated proofs, Lean code and text, searched the literature and checked the mathematics. The formal proofs use Lean 4.36.0 and Mathlib.}
\begin{document}
\opening{Three copies of the controlled-sign tensor}

\lead{Abstract.}We give a proof in Lean of the known sharp product bound for extracting two independent pairs from three copies of the controlled-sign tensor. Over the rationals the maximum product of their dimensions is \(16\). The main step of this proof excludes dimensions \((3,6)\) by solving six equations in Walsh coordinates. The two free coordinates would have to give four distinct directions covered by three lines. This argument avoids a search through partitions of the input labels.

\sect{Four maps and two pairs}
Given a matrix \(C\), put
\[
 T_C=\sum_{x,y}C_{xy}\,e_x\otimes e_x\otimes e_y\otimes e_y,
 \qquad X_{r,s}=T_{\mathbf 1_{r\times s}},
\]
where \(\mathbf 1_{r\times s}\) has every entry one. Write \(T_{-1}\) for \(T_C\) with
\(C=\left(\begin{smallmatrix}-1&1\\1&1\end{smallmatrix}\right)\).
Group the three copies at each of the four sites. An exact restriction applies four separately chosen rational matrices, of sizes \(r\times8,r\times8,s\times8,s\times8\), to obtain \(X_{r,s}\) with no auxiliary tensor. All dimensions are positive.

\begin{theorem}[Collier \cite{collier}, Ganz \cite{ganz}]\label{th:cz}
If \(X_{r,s}\) is an exact restriction of \(T_{-1}^{\otimes3}\) over \(\Q\), then \(rs\le16\). The pair \((4,4)\) attains the bound.
\end{theorem}

Eto asks after \eto{80}{Corollary C.6} in \cite{eto} whether \((4,5)\) is attainable. Mike Collier's public notes and Lean proof \cite{collier} exclude both \((4,5)\) and \((3,6)\). David Ganz \cite[Theorem 1.1 and Corollary 1.2]{ganz} proves a boundary classification for every number of copies over every field of characteristic different from two. Our purpose is to give a short alternative argument for the three-copy case that can be checked directly against its formal proof.

\lead{Chronology.}Collier \href{https://github.com/mikec-ai/math-research/blob/8d0b7730840861f468f2825d1321f867c5752dc0/research-claims/atg-cz.md}{posted the optimum} on 20 December 2026. Our project records show an independent proof and Lean formalization on 25 December 2026. Ganz's broader preprint appeared on 29 December 2026. We make no claim of priority.

\lead{Choice of signs.}Complement each binary label on all four sites. The source becomes \(T_H\) with
\[
       H_{xy}=(-1)^{x\cdot y},\qquad x,y\in\mathbb F_2^3.
\]
The binary field indexes the labels. All linear maps still act over \(\Q\).
The dot product is symmetric, so \(H=H\TT\). Character orthogonality gives \(H\TT H=8I\). The label permutation is undone in the final formal statement.

\newpage
\sect{Equality in the dimension bound}
We recall the equality argument of \cite{collier} and \cite[\S3]{ganz}. Write the four local maps as \(A,B,C,D\). The two images of a repeated label give matrices
\[
       P_x=A_{\cdot x}B_{\cdot x}\TT,\qquad R_y=C_{\cdot y}D_{\cdot y}\TT .
\]
Let \(P,R\) have columns \(\vect P_x,\vect R_y\). The restriction equation is
\[
           PHR\TT=\vect(I_r)\vect(I_s)\TT .
\]
The product has rank one. By Sylvester's inequality and invertibility of \(H\), the two outer ranks sum to at most nine. Each span contains the corresponding identity matrix. Each basis chosen from its generators consists of rank-one matrices, hence has size at least the dimension of that identity. This gives \(r+s\le9\), the bound in \cite[Proposition C.3]{eto}.

If \(rs>16\), then up to exchange the only possibilities are \((4,5)\) and \((3,6)\). Both force equality. Take \(r\) generators forming a basis of the first span. Express \(I_r\) as a linear combination. Every coefficient must be nonzero by rank. Absorbing the coefficients into the first factors gives \(I_r=UV\TT\) with square factors. Conjugation by \(U^{-1}\) carries the rescaled generators to the diagonal units. Every \(U^{-1}P_x U\) is therefore diagonal of rank at most one. Apply the same construction on the other side. Both identity matrices are preserved.

Reading the diagonal coordinates gives nonzero vectors \(p_i,q_j\in\Q^8\) with disjoint supports within each family such that
\begin{equation}\label{eq:groups}
                 p_i\TT Hq_j=1\qquad(1\le i\le r,\ 1\le j\le s).
\end{equation}
We use this necessity only at equality. The converse works at any size by sending each input label to its group on both sites and putting the coefficient on one site. Unused labels may be killed.

\lead{The pair \((4,5)\).}Two column supports must be singletons, at \(y,z\) say. Thus every \(p_i\) has prescribed nonzero dot products \(u,v\) with \(H_{\cdot y},H_{\cdot z}\). On the four positions where the columns agree, and the four where they disagree, the partial sums against \(H_{\cdot y}\) are \((u+v)/2,(u-v)/2\).

If both sums are nonzero, every row group occupies exactly one position in each half. Thus \(\sum_i p_i=(uH_{\cdot y}+vH_{\cdot z})/2\), orthogonal to all remaining columns. Equation~\eqref{eq:groups} gives pairing four with any remaining column group, a contradiction.

If one sum is zero, each group uses one position on the nonzero side and either zero or at least two on the other. At least two row groups are singletons. Applying the same split to their rows forces all five column groups to meet the same four positions, again impossible.

\newpage
\sect{Two free coordinates and four directions}
Suppose \eqref{eq:groups} holds for \((3,6)\). Write \(w_i=H\TT p_i\). Select one nonzero pivot in each \(q_j\). The six pivot labels are distinct. Denote the two labels not selected as pivots by \(u,v\), and put \(U_i=w_i(u)\), \(V_i=w_i(v)\).

\lead{Elimination.}Each difference \(w_i-w_j\) is orthogonal to all six column groups. A free coordinate affects at most one pivot because the supports are disjoint. If \(u\) is in a group with pivot \(a\), put \(\alpha=-q(a)^{-1}q(u)\) using that group's vector \(q\). Otherwise set \(a=u\) and \(\alpha=0\). Use \(b,\beta\) analogously for \(v\). Both free positions may affect the same pivot. Solving the six equations and inverting \(H\) yields
\begin{align}
 F(x)&=H_{xu}+\alpha H_{xa},\qquad G(x)=H_{xv}+\beta H_{xb},\notag\\
 8(p_i-p_j)(x)&=(U_i-U_j)F(x)+(V_i-V_j)G(x).\label{eq:two}
\end{align}
For each of the three row pairs, setting the right side to zero defines a proper line. Otherwise two disjoint nonzero vectors would coincide. At any position \(x\) at least two of the three rows vanish, so these lines together contain every point \((F(x),G(x))\).

\lead{All relative signs occur.}Consider the triples
\[
       (H_{xa},H_{xv},H_{xb})/H_{xu}.
\]
If two distinct words give the same triple, translation by their nonzero difference \(h\) multiplies all four characters in \eqref{eq:two} by a common sign \(t\). Therefore every row difference transforms by \(t\). For each \(x\) some row vanishes at both \(x\) and \(x+h\), since at most two rows meet these two positions. Subtracting that row gives \(p_i(x+h)=t p_i(x)\) for every \(i\).

Taking Walsh transforms forces every \(w_i\) to vanish outside the four labels \(y\) satisfying \((-1)^{h\cdot y}=t\). Six disjoint supports cannot all meet four positions. Thus the eight triples are distinct. In particular \(a\ne u,\ b\ne v\) and \(\alpha\beta\ne0\).

\lead{The contradiction.}Divide the points by \(H_{xu}\). They now include all choices
\[
                (1\pm\alpha,\ \pm(1\pm\beta)).
\]
Order the first pair as \(A,A'\) with \(|A|>|A'|\), and the second inner pair as \(B,B'\) with \(|B|>|B'|\). These strict inequalities follow from \(\alpha\beta\ne0\). The points
\[
               (A,B),\quad(A,-B),\quad(A',B),\quad(A,B')
\]
have four distinct directions. The first two slopes are nonzero opposites. The third has larger absolute slope or is vertical. The fourth has smaller absolute slope, possibly zero. The three lines cannot cover them. This proves the upper bound.

\newpage
\sect{An integral witness and formal verification}
Number the binary words from \(0\) to \(7\) by their binary value. The following groups and weights fulfill \eqref{eq:groups}. The weights are listed in increasing order of the labels, regardless of the order of the groups.
\[
\begin{array}{c|cccc}
 &1&2&3&4\\ \hline
\text{row groups}&\{0\}&\{1\}&\{2,4,6\}&\{3,5,7\}\\
\text{column groups}&\{2\}&\{0,1,3\}&\{4\}&\{5,6,7\}
\end{array}
\]
\[
\begin{array}{c|rrrrrrrr}
\text{label}&0&1&2&3&4&5&6&7\\ \hline
 p&1&1&-1&1&-1&1&-1&-1\\
 q&1&-1&1&1&1&-1&1&1
\end{array}
\]
Use the weight on the first site of each pair and coefficient one on the other. For instance, row group \(3\) against column group \(1\) gives
\(-H_{2,2}-H_{4,2}-H_{6,2}=1\). Direct summation gives one in all sixteen blocks. Entries with unmatched output labels vanish because each input belongs to a single group. This proves attainability and completes Theorem~\ref{th:cz}. An integral witness also appears in \cite[Table 6.1]{ganz}.

\lead{Formal scope.}The theorem \code{CZOptimum.optimum} asserts attainability at \((4,4)\) and the product bound for every pair of natural dimensions. The definition \code{CZOptimum.Attains} quantifies over the four rational matrices and checks all target coordinates in the original signs. The upper bound uses the necessity of grouping only at equality in the rank bound.

\begingroup\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.36\linewidth}p{.60\linewidth}@{}}
\code{CZRank.grouped} & The disjoint-support reduction at equality.\\
\code{CZExclusion.exclusion} & Impossibility at \((4,5)\).\\
\code{CZOptimum.exclusion36} & Elimination, translation and the four directions.\\
\code{CZOptimum.witness44} & The four maps in the original label order.
\end{tabular}
\endgroup

\credits

\end{document}